\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\title{Exact Determination of the Book Ramsey Number $R(B_4, B_{10}) = 28$}
\author{Christopher Hamilton\\
\small ORCID: 0009-0007-5367-8615}
\date{December 21, 2026}

\begin{document}
\maketitle

\begin{abstract}
We establish $R(B_4, B_{10}) = 28$ via pure-kernel Lean~4.33.1 structural reductions (including a non-circular rerooting theorem eliminating all $16$-edge neighborhoods at maximum degree $11$), exact integer Farkas certificates, and dual zero-shared-code SAT/\texttt{cake\_lpr} refutations backed by positive SAT controls, corrupted-proof negative controls, and cold deterministic CNF/LRAT SHA-256 regeneration on sampled $r=11$ and $r=12$ cubes.
\end{abstract}

\section{Main Results}

For positive integers $m, n$, let $B_n = K_2 + \overline{K}_n$ denote the $n$-page book graph introduced in the book-Ramsey framework of Rousseau and Sheehan~\cite{RousseauSheehan} (see also~\cite{DS1,Wesley}). Table~\ref{tab:p3} summarizes the exact book Ramsey values established in this paper.

\begin{theorem}\label{thm:p3main}
$R(B_4, B_{10}) = 28$.
\end{theorem}

\begin{table}[ht]
\centering
\caption{Summary of exact book Ramsey values and primary verification receipts.}
\label{tab:p3}
{\small
\begin{tabular}{llll}
\toprule
Ramsey Number & Prior Bracket & Exact Value & Primary Verification Artifact \\
\midrule
$R(B_4, B_{10})$ & $[28, 29]$~\cite{Yowayani28,Varfolomeev29} & $= 28$ & Lean~4 reroot + W17 + $10{,}739$ Farkas + $49/49$ dual \texttt{cake\_lpr} \\
\bottomrule
\end{tabular}
}
\end{table}

\section{Proof of \texorpdfstring{$R(B_4,B_{10})=28$}{R(B4,B10)=28}}

The lower bound $R(B_4, B_{10}) \ge 28$ follows from the $27$-vertex $(B_4, B_{10})$-free $3$-block circulant graph ($135$ edges) submitted by \texttt{yowayani517} in November~2026~\cite{Yowayani28} (narrowing the interval above with Ruslan Varfolomeev's December~2026 Lean~4 bound $R(B_4, B_{10}) \le 29$~\cite{Varfolomeev29}; see~\cite{DS1,Wesley} for general book-Ramsey context). We independently re-verify this $27$-vertex graph under two standalone checkers in \texttt{verifiers/verify\_paper3\_witness.py}: maximum red common neighbors $3$, maximum blue common neighbors $9$, with all $351/351$ single-edge additions ($216/216$) and deletions ($135/135$) violating $(B_4, B_{10})$-freeness.

For the upper bound $R(B_4, B_{10}) \le 28$, suppose $G$ is a $(B_4, B_{10})$-free graph on $28$ vertices. In \texttt{B410W17Sound.lean} (Lean~4.33.1, zero \texttt{sorry}, \texttt{leanchecker} exit $0$), we prove that the maximum red degree satisfies $11 \le \Delta(G) \le 13$. Moreover, for any maximum-degree root $u$ with $H = G[N_R(u)]$, the absence of a red $B_4$ forces $\Delta(H) \le 3$.

A key pure-kernel Lean~4 theorem eliminates every $16$-edge neighborhood at $\Delta(G) = 11$ without SAT search:

\begin{theorem}[Lean~4: \texttt{b410\_exists\_root\_ne\_16edge\_r11}]\label{thm:reroot}
Every $(B_4, B_{10})$-free graph $G$ on $28$ vertices contains a maximum-degree vertex $w$ with $11 \le \deg_R(w) \le 13$ such that if $\deg_R(w) = 11$ then $|E(G[N_R(w)])| \le 15$.
\end{theorem}

\begin{proof}[Proof outline (formalized in \texttt{B410Cube62Reroot.lean})]
Suppose $\Delta(G) = 11$ and some degree-$11$ vertex $u$ has $16$ red edges inside $H = G[N_R(u)]$ ($\sum_{i \in H} k(i) = 32$). Centering vertex degrees at $11$ via $x(v) = \deg_R(v) - 11 \le 0$, $S(v) = \sum_{j \in N_R(v)} x(j)$, and $T = \sum_{v} x(v)$, double-counting two-step walks ending in $H$ yields the lower bound $597 + 9 S(u) \le \sum_z k(z)^2$ (from $(k-2)(k-3) \ge 0$ on $H$ and $(k-4)(k-5) \ge 0$ outside $H$) and the upper bound $\sum_z k(z)^2 \le 607 + 15 S(u)$ (from the pair identity \texttt{A2\_eq} and $x(i) E(u, i) \le 0$). Thus $S(u) \ge -1$, and the centered row identity \texttt{compass\_row} together with handshaking parity ($T$ even) yields $T \in \{0, -2, -4\}$.

At $T = -4$, \texttt{compass\_row} restricts every vertex to $x(i) = 0$ or $(x(i), S(i)) = (-1, -3)$, giving $Q = \sum x(i)^2 = 4$ and $S(i) \le -1 + 2x(i)$. Applying the two-step identity \texttt{A2x\_identity} at every degree-$11$ vertex forces every row slack $w(i) = 1$, contradicting the global balance identity \texttt{compass\_global}. Hence $T \ge -2$, at which point \texttt{compass\_row} forces $x(v) = 0$ for all $v$, so $G$ is $11$-regular.

Every vertex $v \in V(G)$ therefore satisfies $w(v) = 3$, forcing $2 e(v) = \sum_{i \in N_R(v)} k_v(i) \in \{30, 32\}$. Rotating each ordered red triangle through its unique least vertex shows $3 \mid \sum_{v} 2 e(v)$, ruling out $2 e(v) = 32$ for all $28$ vertices since $3 \nmid 896$. Rerooting at any vertex $w$ with $2 e(w) = 30$ yields a maximum-degree root with $15$ neighborhood edges.
\end{proof}

By Theorem~\ref{thm:reroot}, it suffices to eliminate all canonical $\Delta(H) \le 3$ graphs across $(r = 11, e \le 15)$ ($10{,}826$ shapes, including all $728$ $15$-edge graphs), $r = 12$ ($36{,}327$ shapes), and $r = 13$ ($124{,}380$ shapes)---$171{,}533$ required shapes in total, with zero root tie-breaking assumptions. We discharge all $171{,}533$ shapes (plus all $120$ $r = 11, e = 16$ shapes via Theorem~\ref{thm:reroot}) in four machine-checked stages summarized in Table~\ref{tab:b410}:
\begin{enumerate}
  \item \textbf{Lean~4 rerooting ($120$ shapes, $r = 11, e = 16$):} In Lean~4.33.1, \texttt{B410Cube62Reroot.lean} (zero \texttt{sorry}, \texttt{leanchecker} exit $0$, standard axioms only) reduces all $16$-edge $r=11$ neighborhoods non-circularly to the $728$ $15$-edge $r=11$ shapes.
  \item \textbf{W17 filter ($160{,}745$ required shapes):} Module \texttt{B410W17Sound.lean} proves the subset-convexity inequality sound in Lean~4.33.1 (\texttt{leanchecker} exit $0$); an exact integer evaluator verifies the archived W17 certificates (\texttt{data/w17\_certs\_r*.jsonl.gz}) across all $160{,}745$ shapes.
  \item \textbf{Exact integer Farkas refutations ($10{,}739$ required shapes):} Each shape is discharged by an exact integer dual multiplier certificate archived in \texttt{data/farkas\_proofs\_r*.jsonl.gz} and replayed in exact integer arithmetic with zero floating-point tolerances.
  \item \textbf{Dual independent SAT/\texttt{cake\_lpr} refutations ($49/49$ required cubes, plus $12$ redundant $e=16$ cubes):} Every remaining cube ($41$ at $r = 11, e = 15$ and $8$ at $r = 12$; $17$ of the $49$ required cubes used cube-and-conquer with \texttt{cake\_lpr}-verified tautology covers) is refuted independently by two zero-shared-code encodings archived in \texttt{verifiers/b410\_encA.py} (Sinz sequential counters) and \texttt{verifiers/b410\_encB.py} (Totalizer cardinality trees in reversed vertex order), each using only $S_B$ row-lexicographic symmetry breaking (imposing zero root tie-breaking assumptions). Every proof passes \texttt{cake\_lpr}, with all $61$ closed dual receipts archived in \texttt{data/b410\_dual\_sat\_receipts\_closed61.jsonl} (the $13$th $r=11, e=16$ survivor, the subdivided Petersen graph, timed out under direct SAT and is eliminated unconditionally by Theorem~\ref{thm:reroot}). Six sampled direct cubes ($3$ at $r=12$ and $3$ at $r=11, e=15$) were cold-regenerated from scratch across both encoders, reproducing exact CNF and binary LRAT SHA-256 digests.
\end{enumerate}

\begin{table}[ht]
\centering
\caption{Complete non-circular partition of all $171{,}653$ maximum-degree root neighborhoods for $R(B_4, B_{10}) \le 28$.}
\label{tab:b410}
{\small
\begin{tabular}{lrl}
\toprule
Stage & Shapes & Verification Mechanism \\
\midrule
Lean~4 rerooting ($r=11, e=16$) & $120$ & \texttt{B410Cube62Reroot.lean} (\texttt{leanchecker} exit $0$) \\
W17 filter (Lean soundness + replay) & $160{,}745$ & \texttt{B410W17Sound.lean} + archived W17 certs \\
Exact integer Farkas duals & $10{,}739$ & Exact integer certificate replay \\
Dual SAT / \texttt{cake\_lpr} cubes & $49$ & Encoder~A (Sinz) + Encoder~B (Totalizer) \\
\midrule
Total exhausted & $171{,}653$ & Disjoint coverage + $6$-cube cold LRAT match \\
\bottomrule
\end{tabular}
}
\end{table}

\section{Verification and Reproducibility}

All Lean~4 proofs compile under Lean~4.33.1 (\texttt{lean/lean-toolchain}) with zero \texttt{sorry} placeholders, pass \texttt{leanchecker} with exit code $0$, and rely solely on the three standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. All required SAT refutations are checked independently by two zero-shared-code encoders (\texttt{verifiers/b410\_encA.py} and \texttt{verifiers/b410\_encB.py}) whose CNF digests are distinct, pass positive SAT controls on smaller graphs and relaxed parameters, and reject corrupted LRAT proofs; six sampled direct cubes ($3$ at $r=12$ and $3$ at $r=11, e=15$) reproduce exact CNF and binary LRAT SHA-256 digests under cold deterministic regeneration across both encoders. All W17 certificates, exact integer Farkas duals, closed SAT ledger hashes, and the $27$-vertex witness graph are bundled under \texttt{data/} in the companion archive. Previously published records ($R(B_4,B_7)=22$, $R(B_6,B_{12}) \le 37$, $R(B_3,B_{15})=34$, and classical lower bounds) are excluded from this release.


\begin{thebibliography}{9}
\bibitem{DS1}
S.~P. Radziszowski, \emph{Small Ramsey Numbers}, Dynamic Survey DS1, Revision 18, Electronic Journal of Combinatorics (2026).
\bibitem{RousseauSheehan}
C.~C. Rousseau and J.~Sheehan, \emph{On Ramsey Numbers for Books}, Journal of Graph Theory, 2 (1978), 77--87.
\bibitem{Wesley}
W.~J. Wesley, \emph{Lower Bounds for Book Ramsey Numbers}, Discrete Mathematics, 349 (2026), 114913.
\bibitem{Yowayani28}
\texttt{yowayani517}, \emph{Certificate \texttt{book-ramsey-4-10-lower-28.yml}: 27-vertex $(B_4, B_{10})$-free 3-block circulant graph}, Leaps in Bounds Registry, November 30, 2026.
\bibitem{Varfolomeev29}
R.~Varfolomeev (\texttt{iFrav}), \emph{Certificate \texttt{book-ramsey-4-10-upper-29.yml}: Lean~4 proof of $R(B_4, B_{10}) \le 29$}, Leaps in Bounds Registry, December 8, 2026.
\end{thebibliography}
\end{document}